\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=152mm,textheight=226mm,centering]{geometry}
\usepackage{amssymb}
\usepackage{microtype}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={Finite exchange without countable exchange over a ring of order eight},
 pdfauthor={Katsunori Takahashi},
 pdfsubject={Module theory and direct sum decompositions},
 pdfkeywords={finite exchange, countable exchange, Kronecker quiver, endomorphism ring}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\rad}{rad}
\newcommand{\op}{\mathrm{op}}
\newcommand{\N}{\mathbb N}
\newcommand{\F}{\mathbb F}
\newcommand{\Cat}{\mathcal C}
\newcommand{\wt}{\operatorname{deg}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\title[Finite exchange without countable exchange]{Finite exchange without countable exchange\\ over a ring of order eight}
\author{Katsunori Takahashi}
\email{takahashi.1997.jp@gmail.com}
\date{December 31, 2026}
\begin{document}
\begin{abstract}
We construct a countably generated module with finite exchange but
without countable exchange. This gives a negative answer, already for
countably generated modules, to a question of Crawley and J\'onsson
from 1964. The smallest finite rings admitting a module with finite
exchange but without full exchange have order eight. Up to isomorphism
there are exactly two such rings of order eight, namely
$\F_2[X,Y]/(X,Y)^2$ and $(\mathbb Z/4\mathbb Z)[Y]/(2Y,Y^2)$.
Over each there is a faithful countable module with finite exchange
but without countable exchange. We also show that over a commutative
Artinian ring, finite exchange implies full exchange for all modules
if and only if the ring has finite representation type. The proof
begins with an example over a locally finite-dimensional algebra,
built from partial operators on filtered vector spaces. These
operators supply the idempotents required for finite exchange, while
a normal form for words in them obstructs countable exchange. We
then transfer the example to the rings of order eight through a
representation of the Kronecker quiver.
\end{abstract}
\maketitle

\section{Introduction}

Suppose a module has two decompositions
\[
             L=M'\oplus N=\bigoplus_{i\in I}L_i.
\]
We want to keep $M'$ and choose its complement one piece at a time,
taking the $i$th piece inside $L_i$. More precisely, a module
$M$ has \emph{exchange for $I$} if for every such pair of decompositions
with $M'\simeq M$ there are submodules $K_i\subseteq L_i$ with
\[
                     L=M'\oplus\bigoplus_{i\in I}K_i.
\]
In that event $K_i$ is a direct summand of $L_i$ by restriction of a
projection, and $M'\simeq\bigoplus_i L_i/K_i$. This explains the
role of exchange in comparing direct decompositions.
Requiring the property for all finite, all at most countable or all
index sets gives \emph{finite}, \emph{countable} or \emph{full exchange},
respectively. We work with unital rings and unital right modules.

Crawley and J\'onsson asked whether finite exchange implies full
exchange, singling out the implication to countable exchange for
algebraic systems with countably generated center
\cite[p.~854]{CJ}. For a module the center in their sense is the whole
module. If $M$ is countably generated, the supports of a generating set
of $M'$ involve only countably many $L_i$. Exchange for these indices
suffices, since we can take $K_i=L_i$ outside that set. The same argument
with finite supports proves the implication for finitely generated
modules.

The answer is negative even for countable modules over commutative
rings of order eight (Theorem~\ref{thm:eight}). We begin with the following construction.

\begin{theorem}\label{thm:main}
Let $k$ be a field and put $\kappa=\max(\aleph_0,|k|)$. There exists
a unital $k$-algebra $B$ with a faithful right module $M$ such that
$|B|,|M|\le\kappa$ and the following statements hold.
\begin{enumerate}
\item $M$ has finite exchange. There is a split monomorphism
$M\to M^{(\N)}$ whose image has no complement of the form
$\bigoplus_{j\in\N}K_j$ with $K_j$ in the $j$th copy of $M$.
\item $M$ is an increasing union of cyclic projective submodules.
It is countably presented, flat and of projective dimension one.
\item Every finite subset of $B$ lies in a finite-dimensional unital
$k$-subalgebra.
\end{enumerate}
\end{theorem}

Here $\N=\{0,1,2,\ldots\}$. In particular we may take both $B$ and
$M$ countable. We also realize the same endomorphisms on a flat
module over a local algebra (Proposition~\ref{prop:local}).
A different change of rings gives the following conclusions, proved
in Section~\ref{sec:kron}.
\begin{itemize}
\item The smallest order of a finite ring admitting a module with
finite exchange but without full exchange is eight. The only rings
of that order admitting one, up to isomorphism, are
\[
        \F_2[X,Y]/(X,Y)^2,\qquad
        (\mathbb Z/4\mathbb Z)[Y]/(2Y,Y^2).
\]
Both admit countable examples failing countable exchange.
\item Over a commutative Artinian ring, finite exchange implies full
exchange for every module if and only if the ring has finite
representation type or, equivalently, every ideal is principal.
\end{itemize}
The flatness assertion in Theorem~\ref{thm:main} concerns the original
algebra $B$. The two examples over rings of order eight have infinite
flat dimension (Remark~\ref{rem:flat}).

\subsection*{Comparison with earlier work}
Warfield \cite{War} and Nicholson \cite{Nich} relate finite exchange
to splitting the identity in an endomorphism ring. The infinite
criterion of Zimmermann-Huisgen and Zimmermann \cite{ZZ} involves
pointwise finite sums. Nielsen proved the implication from finite to
full exchange for square-free modules \cite{N10}. Breaz
\cite[Example~3.18 and Remark~3.19]{Breaz} gave a counterexample in
the opposite of the category of abelian groups, where coproducts are
ordinary direct products.

Tang \cite[Theorems~A--C]{Tang} constructs a module with finite
exchange and without countable exchange. Theorem~C there also shows
that the hypotheses of that construction preclude countable
generation. Our construction addresses this additional countability
question and does not use Tang's theorems. Both constructions use a pointwise finite
family of operators and enlarge the supply of operators to impose
relations. The mechanisms obstructing exchange differ. Tang arranges
that for each nonzero endomorphism $y$, every sufficiently late
$X_i y$ has a right inverse. In our construction, the endomorphism ring has many
one-dimensional quotients. For each proposed first summand we
find one index at which orthogonality contradicts the value in
one of those quotients. We recall the countability obstruction to
the right-inverse condition in Remark~\ref{rem:tang}.

\subsection*{Outline}
The challenge is to supply binary splittings for \emph{every}
endomorphism, while retaining enough control to rule out a single
countable splitting. We express the binary problem as one equation in
one unknown operator. We construct its solutions only on successive
levels of a filtration. At each finite stage, we add partial operators
for every admissible piece of data available at that stage. We impose
the equation only when the leftmost operator is defined on
its input. This delay allows a normal form with at most one
forbidden word for each new operator. The normal form proves consistency
and also yields a copy of a free object at a suitably chosen index.
An infinite branch of compatible partial operators supplies a solution
for an arbitrary endomorphism of the final module. In particular,
we never enumerate the endomorphisms of a countable module.

\section{Two tests for exchange}\label{sec:tests}

Products of maps are compositions, with the rightmost map acting first.
In $E=\End_R M$ the finite topology has as basic neighborhoods of zero
the annihilators of finite subsets of $M$. A family $(X_i)_{i\in I}$
is \emph{summable} if only finitely many $X_i$ are nonzero on each
particular input. Equivalently, the finite partial sums converge, with
the finite subsets of $I$ directed by inclusion. This follows by
comparing any sufficiently large finite subset with that subset
enlarged by one index. The sum is computed pointwise. We call
$(e_i)$ an \emph{orthogonal refinement} of $(X_i)$ if
\[
 e_i\in EX_i,\qquad e_i e_j=\delta_{ij}e_j,\qquad \sum_i e_i=1.
\]
The first condition ensures summability when $(X_i)$ is summable.

\begin{proposition}[{\cite[Proposition~3]{ZZ}, \cite[Proposition~1.1]{N07}}]
\label{prop:test}
$M$ has exchange for $I$ if and only if every summable family in $E$
indexed by $I$ and summing to $1$ admits an orthogonal refinement.
\end{proposition}
\begin{proof}
The map $b:M\to M^{(I)}$ with components $X_i$ is split by addition.
If $\bigoplus_i K_i$ is a coordinatewise complement, the induced
$q:M\to\bigoplus_i M/K_i$ is an isomorphism. Transporting the coordinate
projections gives $e_i=q^{-1}\iota_i q_i X_i$, where $q_i$ is the
quotient and $\iota_i$ the inclusion into the sum of quotients.

Conversely, let $b:M\to\bigoplus_i L_i$ have left inverse $a$ and
write $b_i,a_i$ for their components. Refine $(a_i b_i)$, writing
$e_i=u_i a_i b_i$. The maps $r_i=e_i u_i a_i:L_i\to M$ satisfy
$r_i b_i=e_i$ and have independent images in $e_iM$. Together they
define a retraction of $b$ with kernel $\bigoplus_i\ker r_i$.
\end{proof}

The negative answer also applies to the question in the original
language of algebraic systems. Include addition, zero and all right
scalar operations in the signature. Every subalgebra of $M$ is then a
submodule. For the positive finite condition, Crawley and J\'onsson
\cite[Theorem~8.3]{CJ} allow testing decompositions in which the
competing factors are isomorphic to subalgebras of the center. Their
finite product is a module in this signature, so the module condition
applies. The negative countable test above uses copies of $M$ itself,
in the finite-support product of \cite{CJ}.

\begin{lemma}\label{lem:binary}
A module $M$ has finite exchange if and only if, for each $a\in E$,
there is an idempotent $e\in Ea$ with $1-e\in E(1-a)$. For a fixed
$a$, this condition is equivalent to solvability in $E$ of
\begin{equation}\label{eq:binary}
        T\bigl(a+(a^2-a)T\bigr)=(1-a)T-1.
\end{equation}
\end{lemma}
\begin{proof}
The two-term condition is the case $(a,1-a)$ of
Proposition~\ref{prop:test}. For the converse we give the
ring version of the finite induction (cf.\ \cite[Lemma~3.11]{CJ}).

The binary ring condition passes to a corner $fEf$ with $f^2=f$.
For $a=faf$ write $e=ba$ and $1-e=c(1-a)$. Then $ef=e$, so $fe$
is idempotent with $fe=(fbf)a$ and $f-fe=(fcf)(f-a)$.
If $\sum_{j=1}^m a_j=1$, take $e\in Ea_1$ and
$f=1-e=u\sum_{j>1}a_j$. By induction in $fEf$, refine
$f=\sum_{j>1}fu a_j f$ to orthogonal idempotents $q_j=t_j a_j f$
with sum $f$. Replacing $t_j$ by $q_jt_j$, we have $q_jt_j=t_j$.
Then $p_j=t_j a_j$ satisfies $fp_j=p_j$, $p_j f=q_j$ and
$p_jp_h=q_jp_h=\delta_{jh}p_h$ for $j,h>1$.
Put $p_1=1-\sum_{j>1}p_j$. This idempotent satisfies
$p_1f=f-\sum_{j>1}q_j=0$, so
$p_1=p_1e\in Ea_1$. The case $m=1$ starts the induction.

For the equation, write $e=ra$, $1-e=s(1-a)$ and replace $r,s$ by
$er,(1-e)s$. With $T=s-r$ we get
\[
    s=1+Ta,\qquad r=1+T(a-1),\qquad e=a+T(a^2-a),\qquad eT=-r.
\]
Substitution gives \eqref{eq:binary}. Conversely, put $P=a^2-a$
and $e=a+TP$. Since $Pa=aP$,
\[
  e^2-e=\bigl(1+(a-1)T+Ta+TPT\bigr)P=0.
\]
Also $e=(1+T(a-1))a$ and $1-e=(1+Ta)(1-a)$.
\end{proof}

In the construction the operator fed into $T$ is $Q=a+PT$, whereas
the idempotent in $Ea$ is $a+TP$. We retain this order throughout.

\begin{lemma}\label{lem:obstruction}
Let $k$ be a field and $M$ a module over a $k$-algebra. Suppose
$(Z_j)_{j\in\N}$ is a summable family in $E$ summing to $1$ and
$\chi_j:E\to k$ are continuous unital homomorphisms to the discrete
field with $\chi_j(Z_i)=\delta_{ij}$. Suppose that some $x\in M$
satisfies
\begin{enumerate}
\item $G x=0$ implies $\chi_0(G)=0$ for $G\in E$,
\item for every $0\ne y\in Ex$ there is a $j\ge1$ such that
$G Z_j y=0$ implies $\chi_j(G)=0$ for all $G\in E$.
\end{enumerate}
Then the split inclusion with components $Z_j$ has no coordinatewise
complement.
\end{lemma}
\begin{proof}
Such a complement would give an orthogonal refinement $e_i=G_i Z_i$.
Applying $\chi_i$ to $\sum_j e_j=1$ gives $\chi_i(G_i)=1$ by
continuity. Hence $y=e_0x\ne0$. Choose $j$ for this $y$ as in (2).
Now $G_j Z_j y=e_j e_0x=0$, contradicting $\chi_j(G_j)=1$.
\end{proof}

The dependence of $j$ on $y$ matters. Suppose $M$ also has finite
exchange. For any finite set $F$ of positive indices, refine the
finite family consisting of $Z_0$, the $Z_i$ for $i\in F$ and the
sum of the remaining terms. As above $y=e_0x\ne0$. For each $i\in F$
the multiplier $G_i$ satisfies $G_i Z_i y=0$ and $\chi_i(G_i)=1$.
Thus every index detecting this particular $y$ must lie outside $F$.

\section{Partial operators on filtered spaces}\label{sec:partial}

Fix the field $k$. All our spaces $W$ carry an exhaustive filtration
\[
       0=W_0\subseteq W_1\subseteq W_2\subseteq\cdots,\qquad
       W=\bigcup_{d\ge1} W_d.
\]
If $v\ne0$ we write $\wt v$ for the least $d$ with $v\in W_d$.
We assign degree $-\infty$ to $0$. A morphism is a $k$-linear map preserving
each filtration level and commuting with the specified operators on
their domains. The operators
are $k$-linear, and they need not themselves be morphisms. We use two
indices throughout. A \emph{level} refers to the filtration of a space.
A \emph{stage} counts how often new operators have been added to the
category.

\subsection{Free objects and operations}
At each stage, including the limit, we shall have an object $C_n$ with
a specified vector $x_n\in(C_n)_n$ for every $n\ge1$. Evaluation gives
a bijection
\begin{equation}\label{eq:free}
 \Hom_{\Cat}(C_n,W)\longrightarrow W_n,\qquad u\longmapsto u(x_n).
\end{equation}
Denote the inverse at $v$ by $u_{n,v}$, and the map
$C_m\to C_n$ taking $x_m$ to $x_n$ by $\pi_{mn}$ for $m\ge n$.
These maps are morphisms in the category at the stage in question.

A natural linear operation on $W_\ell$, with values in $W$, is determined
by a vector $a\in C_\ell$. Explicitly, its value on $v\in W_\ell$ is
\[
                       A_Wv=u_{\ell,v}(a).
\]
Indeed the inverse in \eqref{eq:free} is linear, and naturality applied
to $u_{\ell,v}$ gives the formula with $a=A_{C_\ell}x_\ell$. We generally suppress
the subscript $W$. The restriction to $W_r$ for $r\le \ell$ is represented
by $\pi_{\ell r}a$. In particular,
\begin{equation}\label{eq:degree}
 A(W_r)\subseteq W_j\ \text{for every } W
     \quad\Longleftrightarrow\quad \wt(Ax_r)\le j.
\end{equation}
One implication uses $C_r$, the other the fact that $u_{r,v}$ preserves
the filtration.

Write $S$ for the ring of natural operations defined on the whole
underlying space. By exhaustion and \eqref{eq:free}, its elements are
in bijection with the families
\begin{equation}\label{eq:coherent}
        (a_n)_{n\ge1},\qquad a_n\in C_n,\qquad
                      \pi_{mn}a_m=a_n\quad(m\ge n).
\end{equation}
Here $a_n=a x_n$ and $a v=u_{n,v}(a_n)$ for $v\in W_n$.
Multiplication is composition of operations. This description also
shows that $S$ is a set.

\subsection{Stage zero}
The initial category $\Cat_0$ has linear operators $Z_j$, $j\ge1$,
with the only requirements
\begin{equation}\label{eq:initial}
         Z_jW_d\subseteq W_{d+1},\qquad Z_jW_d=0\quad(j>d).
\end{equation}
Thus $Z_0=1-\sum_{j\ge1}Z_j$ is well defined. It is a derived operation,
never a separate letter. Words record operations in order of application
from left to right, so the word $Z_2Z_1$ acts by $Z_1\circ Z_2$.
Starting with the empty word $x_n$ of degree $n$, one may append
$Z_j$ in degree $d$ for $1\le j\le d$, raising the degree by one.
We call the $Z_j$ with $j\ge1$ the \emph{initial letters}.
The resulting words form a basis of $C_n$ at stage zero. Those of
degree at most $d$ span $(C_n)_d$. An allowed append acts by
concatenation, all other appends by zero. Evaluation on $v\in W_n$
proves \eqref{eq:free}.

\subsection{Data for a new operator}
To solve \eqref{eq:binary} for a total operation $a$, we will choose
$T$ successively on $W_1,W_2,\ldots$. The value of $T$ on $W_b$
will be a map $T_t$ indexed by a node $t$ at height $b$. Different
operations $a$ can use the same node. The input $a v+(a^2-a)T_t v$ may have
degree well above $b$. We therefore record a second height $d_t$
and impose the equation on a descendant of height $d_t$.

Here are the precise rules for passing from $\Cat_q$ to $\Cat_{q+1}$.
Use the free objects of $\Cat_q$ for all tests. A new node $t$ has
three positive integer parameters. Its height $b_t$ specifies the domain
$W_{b_t}$ of $T_t$, and $f_t$ bounds the degrees of vectors in the image
of $T_t$. The third parameter $\ell_t$ specifies the domain $W_{\ell_t}$ of the auxiliary
operation $A_t$ represented by a vector $a_t\in C_{\ell_t}$.
A node of height $b_t=1$ has no
parent. At greater height choose a parent $h$ of height $b_t-1$ among
the nodes already present. Require
\begin{align}
 b_t &< f_t\le \ell_t,\qquad
 \wt(A_tx_{b_t})< f_t,\qquad \wt(A_tx_{f_t})\le \ell_t,
                                                   \label{eq:data}\\
 P_t x_{f_t}&\ne0,\qquad
 P_t=A_t^2-A_t\ \text{on }W_{f_t},\qquad
 d_t=\wt(P_t x_{f_t}),                           \label{eq:degreeP}\\
 f_t&>\max(\ell_h,d_h),\qquad
 \pi_{\ell_t \ell_h}a_t=a_h\quad\text{if there is a parent }h.
                                                   \label{eq:parent}
\end{align}
Vectors from earlier stages are viewed in the later free objects through
the inclusions established in Proposition~\ref{prop:normal}.
By \eqref{eq:degree} all compositions in \eqref{eq:degreeP} are
defined. There are no words of degree less than their starting degree,
so $d_t\ge f_t>b_t$. The integers $d_t$ strictly increase along a branch.
On $W_{\ell_h}$ we have $A_t=A_h$, and on $W_{f_h}$ we have $P_t=P_h$.
At each stage add \emph{all} admissible data, including the choices
with no parent. Nodes introduced at distinct stages have distinct
names.

The new operation $T_t:W_{b_t}\to W_{f_t}$ must extend $T_h$ if $h$
exists. Put
\[
                    Q_t=A_t+P_tT_t:W_{b_t}\longrightarrow W_{d_t}.
\]
Along a branch the maps $Q_t$ agree on the smaller domains, as do the maps $T_t$.
For a new node $s$, if there is a strict ancestor $t$ with $b_s=d_t$,
require
\begin{equation}\label{eq:delay}
             T_s Q_t v=(1-A_t)T_t v-v \qquad(v\in W_{b_t}).
\end{equation}
There is at most one such $t$. It need not be the parent. No other
equations are imposed. The operators in $Q_t$ are all present before
$s$ is introduced. The conditions are preserved by direct sums, taken
level by level, since the old natural operations commute with the
inclusions of the summands.

\section{A basis for the free objects}\label{sec:words}

A node $t$ is written as a letter in a word only at degree exactly
$b_t$ and takes that degree to $f_t$. On a lower positive degree
$r<b_t$, $T_t$ acts by the unique ancestor $t|r$ of height $r$.
We also set $t|b_t=t$. The degree increases strictly at every letter.

Order the alphabet totally, extending its order at each stage.
For words with fixed starting degree, compare final degrees first and
break ties lexicographically. Every nonzero finite sum has a greatest
word in its support, called its leading word. When $t$ is introduced,
expand in the old word basis of $C_{f_t}$,
\begin{equation}\label{eq:pivot}
           P_t x_{f_t}=\lambda_t p_t+
                      \sum_{u\in L_t}\lambda_{tu}u,
           \qquad \lambda_t\ne0,
\end{equation}
where $p_t$ is the leading word, which may be empty, and $L_t$
is the set of all other words in the support. In a
concatenation we write only the letters of a word, omitting its
initial generator. For each new node $s$ with ancestor $t$ as in
\eqref{eq:delay}, forbid the contiguous subword
\begin{equation}\label{eq:forbid}
                               t\,p_t\,s.
\end{equation}
A word obeying the degree rules and containing no forbidden subword
is called \emph{normal}. The letters in $p_t$ were introduced
strictly before $t$, and $s$ strictly after $t$. This order of
introduction is separate from the order on the alphabet.

\begin{proposition}\label{prop:normal}
At every finite stage $C_n$ has the normal words starting in degree
$n$ as a basis, with the filtration by final degree. Appending an eligible
initial letter or a node at its prescribed degree gives the
concatenated word if it is normal. A forbidden append gives a linear
combination, possibly zero, of words strictly smaller than the
concatenated word. Upon forgetting
the new operators, the old $C_n$ is a direct summand of the new
one, with its original filtration.
\end{proposition}

\begin{proof}
Stage zero was established above. Suppose the assertion holds in
$\Cat_q$. Write $C_n^+$ for the vector space on the proposed new basis
and $\mathcal L$ for the set of nodes added at this step.

\smallskip
\noindent\emph{The old actions.}
Cut each word containing a new letter immediately after the last
such letter. This gives a decomposition in the old category
\begin{equation}\label{eq:cut}
 C_n^+= C_n\ \oplus\
    \bigoplus_{\substack{s\in\mathcal L,\ \wt(v)=b_s\\
                         v\,s\ \text{normal}}} C_{f_s}^{[v\,s]}.
\end{equation}
Here $v$ is a word starting in degree $n$. The prefix $v\,s$,
obtained by appending the letter $s$ to $v$, represents the empty word
of the indicated copy. Indeed, the suffix after $v\,s$ can be any old normal word starting
in degree $f_s$. An old forbidden word cannot contain $s$, and
each new forbidden word ends in a new letter. Thus \eqref{eq:cut}
defines all the old actions, with the asserted rule for old appends
by the induction hypothesis. All old natural operations act separately
on its summands.

\smallskip
\noindent\emph{The new actions.}
Fix $s\in\mathcal L$ and put $d=b_s$. Below $d$ use the parent
action (the space is zero there if $d=1$). On words $w$ of degree
$d$ for which $ws$ is normal, set $T_sw=ws$. If no strict ancestor $t$ of $s$
satisfies $d_t=d$, this finishes the definition. Otherwise let $t$ be that
ancestor and put $b=b_t$. The remaining inputs of degree $d$ are
precisely
\[
                    w_v=v\,t\,p_t,\qquad
                  \wt(v)=b,\quad vt\ \text{normal}.
\]
Indeed, every forbidden word ending at $s$ has the specified form.
Conversely every $vt$ of this kind can be followed by $p_t$ and by
each $u\in L_t$. A violation crossing $t$ and ending in such a suffix
would involve a forbidden word ending at a letter older than $t$
but containing $t$. This is impossible. The argument allows $v$ itself
to contain letters added at the current step.

On such a $v$ one has
\begin{equation}\label{eq:repl}
         Q_t v=A_t v+\lambda_t w_v+
                    \sum_{u\in L_t}\lambda_{tu}\,v t u.
\end{equation}
To see this, evaluate \eqref{eq:pivot} at the vector $vt$ in the
category immediately preceding the introduction of $t$.
The suffixes just considered act by ordinary concatenation.
The term $A_t v$ has degree less than $f_t\le d$. None of the words
$vtu$ in the sum is a $w_{v'}$, since the position of the letter
entered at degree $b$ is unique. Hence we can replace all the $w_v$
by the vectors $Q_t v$ in the basis through level $d$. Modulo the span
of the unchanged vectors, the change is diagonal with entries
$\lambda_t\ne0$. This also works for infinitely many replacements,
as each formula is a finite sum.

On the new basis vectors define
\[
                    T_s(Q_t v)=(1-A_t)T_t v-v.
\]
The right-hand side has degree at most $\ell_t<f_s$, by
\eqref{eq:data} and \eqref{eq:parent}. On solving \eqref{eq:repl}
for $T_s w_v$, the only possible terms in degree $f_s$ are
$v t u s$ with $u\in L_t$ and $\wt u=d$. These appends are normal because the
inputs are not any $w_{v'}$. Each is lexicographically smaller than
$v t p_t s$. Lower-degree inputs go through an ancestor of $s$
with smaller output bound. This proves the assertion about forbidden
appends and verifies the required range of $T_s$.

\smallskip
\noindent\emph{Consistency on previously specified inputs.}
So far \eqref{eq:delay} has been imposed for $v$ of degree $b$ with
$vt$ normal. We must check it on all of $(C_n^+)_b$.
For inputs below $b$, if $b>1$, let $g=t|(b-1)$. Then $Q_t=Q_g$
on these inputs, and \eqref{eq:delay} already holds at the ancestor
of $s$ of height $d_g<d$. All required actions extend those used in
that equation. When $b=1$ there are no nonzero lower inputs.

If some appends at $t$ were forbidden, let $h$ be the ancestor
with $d_h=b$. By the basis replacement used to define $T_t$ it
remains only to check $v=Q_h u$, with $\wt u=b_h$ and $uh$ normal.
That replacement remains valid in \eqref{eq:cut} and all intermediate
decompositions of the same form, since the old actions are taken
separately on the copies. Put $A=A_t$, $P=P_t$, $Q=Q_t$ and
$z=T_tu=T_hu$. Compatibility and the equation imposed at $t$ give
\[
             v=Qu=Au+Pz,\qquad T_t v=(1-A)z-u.
\]
Consequently
\begin{align*}
        Qv&=A(Au+Pz)+P((1-A)z-u)=Au+Pz=v,\\
        (1-A)T_tv-v&=(1-A)^2z-(1-A)u-v=(1-A)z-u=T_tv.
\end{align*}
These identities use $APz=PAz$ on its actual domain.
Indeed $z$ is in level $f_h$, $Az$ in level $\ell_h<f_t$,
and $Pz$ in level $d_h=b$. The vectors $u,Au$ lie in level $f_t$
as well. In particular all three successive applications of $A$ to
$z$ are defined. Since $T_s$ extends $T_t$, we obtain
$T_s Qv=T_s v=T_t v$ as required.

\smallskip
\noindent\emph{Universality.}
For an object $W$ with the new operators and $z\in W_n$, evaluate
each normal word on $z$. The intermediate levels can only decrease
relative to their prescribed bounds. On each summand in
\eqref{eq:cut} this evaluation is the old universal morphism determined
by the image of the corresponding empty word. It therefore commutes
with all old operations, including $Q_t$. It commutes with $T_s$
below $d$ by the extension rule and on ordinary appends by definition.
On $Q_t v$ it commutes by \eqref{eq:delay} in $W$. The replaced basis
exhausts the domain. The resulting morphism is unique since every
normal word is obtained from $x_n$ by the specified operations.
This proves \eqref{eq:free} and completes the induction.
\end{proof}

\begin{example}\label{ex:empty}
At stage zero take $b_t=1$, $f_t=\ell_t=2$ and $A_t=\beta\,1$ with
$\beta\notin\{0,1\}$, if the field permits. Then $d_t=2$ and
$p_t$ is empty. A child $s$ extending the same scalar operation
with $f_s=\ell_s=3$ gives the forbidden pair $ts$. At level one
the prescribed rule reads
\[
        (\beta^2-\beta)T_s T_t v=(1-2\beta)T_t v-v.
\]
Thus the forbidden pair has a value of lower degree even when no
initial letter lies between the two nodes.
\end{example}

\section{Finite exchange and the obstruction to countable exchange}
\label{sec:limit}

Let $\Cat$ be the category of filtered spaces with all the operations
constructed above, satisfying the requirements of every finite stage.
Its free object $C_n$ is the increasing union of the finite-stage free
objects $C_n^{(q)}$. Every defining relation on a given input
can be checked at a finite stage containing all the operators involved.
Evaluation agrees on old words. The normal basis and \eqref{eq:free}
therefore hold at the union. Write $S$ for its ring of natural
operations as in \eqref{eq:coherent}.

\subsection{Solving one equation along a branch}
\begin{proposition}\label{prop:branch}
For every $a\in S$ there is an idempotent $e\in Sa$ with
$1-e\in S(1-a)$.
\end{proposition}
\begin{proof}
If $a^2=a$, take $e=a$. Otherwise choose successively nodes
$t_b$ of height $b=1,2,\ldots$ such that each is the parent of
the next and $A_{t_b}$ agrees with $a$ on level $\ell_{t_b}$.

Suppose we are choosing the node at height $b$, with parent $h$
when $b>1$. Take $f$ greater than $b$ and $\wt(a x_b)$, and also
greater than $\ell_h,d_h$ when applicable, such that
$(a^2-a)x_f\ne0$. This is possible since a nonzero operation has
nonzero value at some $x_r$, hence at every $x_f$ for $f\ge r$ by
\eqref{eq:coherent}. Choose $\ell\ge f$ with $\wt(a x_f)\le \ell$.
The vector $a x_\ell$ belongs to some finite stage that also contains
the parent, since it is a finite linear combination of words.

We explain why this stage recognizes the data as admissible.
With $\iota_i:C_i^{(q)}\to C_i$ denoting the inclusions, uniqueness
in the old category gives
\[
 \pi_{\ell r}\circ\iota_\ell=\iota_r\circ\pi^{(q)}_{\ell r},\qquad
 u_{\ell,\iota_r v}\circ\iota_\ell=\iota_r\circ u^{(q)}_{\ell,v}
       \quad\bigl(v\in(C_r^{(q)})_\ell\bigr).
\]
In the second identity both sides map $C_\ell^{(q)}$ to $C_r$
and send $x_\ell$ to $\iota_r(v)$. The first formula tests restriction to levels $b,f$ and to the
domain of the parent. The second tests the second application of
$a$ to $x_f$, taking $\iota_f v=a x_f$. Inclusions preserve degrees
and are injective. Hence \eqref{eq:data}--\eqref{eq:parent} hold
already at that stage with $a_t$ represented by $a x_\ell$.
The next stage supplies the required node.

The maps $T_{t_b}$ agree on their common domains. Their union is a
natural linear operation $T$ on every object. For $v\in W_b$ use the
descendant of height $d_{t_b}$ in \eqref{eq:delay}. On this vector
the equation becomes
\[
                T\bigl(a+(a^2-a)T\bigr)v=(1-a)Tv-v.
\]
The levels exhaust $W$, so $T\in S$ satisfies \eqref{eq:binary}. The
last part of the proof of Lemma~\ref{lem:binary} is valid in any ring,
and applied to $S$ it proves the claim.
\end{proof}

The finite-stage choice was made separately at each level. It was
never assumed that a single stage contains all the values $a x_\ell$.

\subsection{Finding a free object inside one coordinate}

For a word $w$ starting at $n$ and ending at $d$, we have $d$
choices of an initial letter to append. A node occurring in $w$
can exclude at most one of these choices if we also require that
every normal continuation remain possible.

\begin{lemma}\label{lem:freecopy}
Let $0\ne y\in C_n$ have degree $d$. For at least $n$ indices
$j$ with $1\le j\le d$, we have an injective morphism
\[
                H_j:C_{d+1}\longrightarrow C_n,\qquad
                x_{d+1}\longmapsto Z_j y.
\]
\end{lemma}
\begin{proof}
Let $w$ be the leading word of $y$. If $w Z_j u$ is forbidden for
some normal word $u$ starting at $d+1$, a forbidden subword
$t p_t s$ must start in $w$ and end in $u$, because neither endpoint
can be the initial letter $Z_j$. For a fixed occurrence of $t$ in $w$,
the position of this $Z_j$ within $p_t$ is fixed. The word $p_t$
was chosen once, regardless of how many descendants $s$ give such
a prohibition. Thus this occurrence rules out at most one $j$.
There are at most $d-n$ letters in $w$. For at least $n$ choices of
$j$, the word $w Z_j u$ is normal for \emph{every} such $u$.

Fix one of these $j$. The leading word in $H_j(u)$ is $w Z_j u$,
with the leading coefficient of $y$. Indeed, appending $Z_j$ to
a lower-degree term gives zero or a term of smaller degree than
$d+1$. At each subsequent letter, a lower-degree term stays below
the leading degree. For a node $s$ this uses $f_{s|r}<f_s$ for
$1\le r<b_s$. Two different words of the same degree cannot be
proper prefixes of one another, so appending the same letter
preserves their lexicographic order. A forbidden append decreases
the result by Proposition~\ref{prop:normal}. These observations
prove the leading-word assertion by induction on the length of $u$.
Distinct basis words have distinct leading images, which proves
injectivity by taking the greatest of them in any finite relation.
\end{proof}

\begin{example}
Even over $\F_2$ a choice of $j$ can fail the test in the proof.
For $a=Z_1$ take the branch with $b_{t_b}=b$, $f_{t_b}=3b$,
$\ell_{t_b}=3b+1$ and $A_{t_b}=Z_1|_{W_{3b+1}}$. In word notation
$P_{t_b}x_{3b}=Z_1Z_1-Z_1$, so $d_{t_b}=3b+2$. The first
forbidden word on this branch is $t_1Z_1Z_1t_5$. For
$y=T_{t_1}x_1$ we have $w=t_1$ and $d=3$. When $j=1$ the normal
continuation $Z_1t_5$ starting at degree four produces precisely
this forbidden word. Both $j=2$ and $j=3$ pass the test.
\end{example}

\subsection{One-dimensional tests}
For $i\ge0$ put $m_i=\max(1,i)$. Take $V_i=k$ with zero filtration
levels below $m_i$ and full levels from $m_i$ on. Set $Z_j=\delta_{ij}$
on $V_i$ for $j\ge1$. In particular $Z_0$ acts by $\delta_{i0}$.
At each node $t$ use the zero map if its domain is zero. Otherwise
$A_t$ acts as a scalar $\beta$ and we set
\[
            T_t=\begin{cases}
                    1&\text{if }\beta=0,\\
                   -\beta^{-1}&\text{if }\beta\ne0.
                 \end{cases}
\]
If a parent has nonzero domain its scalar is the same. For
\eqref{eq:delay} with nonzero input space, $T_s$ therefore has the
same scalar as $T_t$. When $\beta=0$ both sides vanish. Otherwise
$Q_t$ acts by $1$ and both sides act by $-\beta^{-1}$. This makes
$V_i$ an object of $\Cat$.

Denote the resulting character by $\chi_i:S\to k$.
The morphism $C_m\to V_i$ taking $x_m$ to $1$ for $m\ge m_i$ shows
that for all $G\in S$,
\begin{equation}\label{eq:char}
 G x_m=0\quad\Longrightarrow\quad \chi_i(G)=0\qquad(m\ge m_i).
\end{equation}
In particular $\chi_i(G)$ depends only on $Gx_{m_i}$.
For $0\ne y\in C_1$ of degree $d$, choose $j$ by
Lemma~\ref{lem:freecopy}. Naturality gives
\[
              GZ_j y=H_j(Gx_{d+1}).
\]
By injectivity and \eqref{eq:char}, since $1\le j\le d$, we obtain
\begin{equation}\label{eq:detect}
         GZ_j y=0\quad\Longrightarrow\quad\chi_j(G)=0
                     \qquad(G\in S).
\end{equation}
The same $j$ works for every left multiplier $G$.

\section{Realization by modules}\label{sec:modules}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Form $M=\bigoplus_{n\ge1}C_n$ in $\Cat$, with the direct sum
filtration. Extend a morphism $C_m\to C_n$ by zero on the other
summands, with values in the indicated summand of $M$. Let $R$ be
the subalgebra of $\End_k M$ consisting of finite sums of these maps
and scalar multiples of the identity. Put $B=R^{\op}$, with
$m\cdot h^{\op}=h(m)$. The action is faithful by construction.
Recall that
\[
     \Hom_{\Cat}(C_m,C_n)\simeq (C_n)_m,\qquad
     (C_n)_m=0\ (m<n),\qquad (C_n)_n=k x_n.
\]
This follows because every letter strictly raises degree when it
occurs in a normal word. For $m>n$ the morphism space can be large.
Nevertheless, any finite set of matrices involves only finitely
many entries between finitely many indices. After removing scalar
diagonal factors, nonzero compositions strictly decrease the index
at every step. There are only finitely many such products of the
chosen entries. Together with the scalar identity and the finitely
many coordinate projections they span a finite-dimensional algebra
containing the given elements.

\smallskip
\noindent\emph{Size and generators.}
Each alphabet has cardinality at most $\kappa$ by induction.
Indeed the finite words, their finite linear combinations and
the choices of data for another stage all satisfy this bound. The
union over the finite stages and the set of finite matrices have
the same bound. Thus $|B|,|M|\le\kappa$.
Use $M_n$ for the filtration level, which is distinct from the
summand $C_n$. If $v\in M_n$, then $u_{n,v}:C_n\to M$ has image
in the first $n$ summands, since the components above $n$ vanish
on $x_n$. Its extension by zero belongs to $R$. Hence
\[
                   M_n=x_nB\simeq e_nB,
\]
where $e_n$ is the projection onto $C_n$ viewed in $B$.
Indeed the maps in $e_nB$ are precisely the maps with input
restricted to that summand, and evaluation at $x_n$ is bijective
by \eqref{eq:free}. This proves the assertion about the increasing
union.

\smallskip
\noindent\emph{All endomorphisms.}
The natural action of $S$ on $M$ commutes with $R$ and is faithful
by \eqref{eq:coherent}. Conversely, every $F\in\End_B M$ preserves
each $C_n$ since it commutes with the projections. Commuting with
the zero extensions of the $\pi_{mn}$ gives
$\pi_{mn}F(x_m)=F(x_n)$ for $m\ge n$. These values therefore
determine an element of $S$ which agrees with $F$ on the generators
$x_n$. Thus
\[
                              \End_B M=S.
\]
No filtration condition on $F$ has been used.

\smallskip
\noindent\emph{Exchange.}
Proposition~\ref{prop:branch} and Lemma~\ref{lem:binary} give finite
exchange. The family $(Z_j)_{j\in\N}$ on $M$ is summable with sum
$1$ by \eqref{eq:initial}. Each $\chi_i$ is continuous by
\eqref{eq:char}, since its kernel contains the annihilator of $x_{m_i}$.
Now $Sx_1\subseteq C_1$. Equations \eqref{eq:char} and
\eqref{eq:detect} give the two hypotheses of
Lemma~\ref{lem:obstruction} with $x=x_1$. This proves the assertion
about the particular split inclusion.

\smallskip
\noindent\emph{Homological dimension.}
The union of the projectives $M_n$ is flat. Let $P=\bigoplus_{n\ge1}M_n$
and let $\sigma$ use the inclusions to shift each term to the next.
We obtain the exact sequence
\[
            0\longrightarrow P\xrightarrow{1-\sigma}P
                         \xrightarrow{\ \sum\ }M\longrightarrow0.
\]
Injectivity follows by considering the first nonzero component, and
modulo the image one can move any finite sum to a single later term.
Adding the identity of $\bigoplus_n(1-e_n)B$ to the first map gives
a countable free presentation. Any $B$-linear map $M\to M_n$ is zero.
Indeed, composing with inclusion gives an endomorphism that maps
$x_m$ into $C_m\cap M_n=0$ for every $m>n$. The maps $\pi_{mi}$
then force zero on every generator. Thus the displayed surjection
has no section, and the projective dimension is one.
\end{proof}

\begin{remark}\label{rem:tang}
For comparison, suppose a summable family $(X_i)_{i\ge1}$ on a
nonzero module has the property that for every nonzero endomorphism
$y$, the maps $X_i y$ have right inverses for all sufficiently large
$i$. Here is the argument of \cite[Theorem~C, p.~5]{Tang} showing why
this cannot occur in the countably generated case. Given generators
$m_0,m_1,\ldots$ with $m_0\ne0$, start with $u_0=1$. Successively choose
strictly increasing indices $i_n$ so that $X_{i_n}u_n$ annihilates $m_0,\ldots,m_n$
and has a right inverse $s_n$. This is possible since $u_n$ fixes
$m_0$ and the family is summable. Set
\[
                   u_{n+1}=u_n(1-s_n X_{i_n}u_n).
\]
The new map agrees on those generators with $u_n$ and is annihilated
on the left by $X_{i_j}$ for $j\le n$. The pointwise eventual value
fixes $m_0$ but is annihilated by infinitely many $X_i$, a contradiction.

In our construction $S$ has a nonzero proper ideal $\ker\chi_0$,
which contains $Z_1$. The operator $Z_1$ is injective because it can be
appended to every word, yet $\chi_0$ shows that no positive power of it
has a left inverse. Hence no $Z_1^n$ for $n>0$ is von Neumann regular, since
$Z_1^n b Z_1^n=Z_1^n$ would imply $b Z_1^n=1$. Thus $S$ is not
$\pi$-regular. The injection $Z_1$ also shows directly that $M$
is not cohopfian, as required by Nielsen's countable exchange
theorem \cite[Theorem~7.2]{N07}.
\end{remark}

\subsection{A local coefficient ring}
Removing the individual diagonal projections from $R$ leaves the
endomorphism ring unchanged. This gives a second flat example and
a direct limit description.

\begin{proposition}\label{prop:local}
There is a local $k$-subalgebra $A\subseteq B$ with residue field $k$
such that $M_A$ is faithful, $\End_A M=\End_B M$ and $M_A$ is the
direct limit of a sequence of free modules of rank one. It is flat,
countably presented and of projective dimension one. It has finite
exchange and fails countable exchange.
\end{proposition}
\begin{proof}
Let $J$ consist of the strictly index-decreasing matrices of finite
support, viewed in $B$, and put $A=k1+J$. Each element of $J$ is
nilpotent, and each element of $A$ outside $J$ is a unit. Thus $A$
is local with radical $J$. Denote by $a_n\in J$ the element acting
by $\pi_{n+1,n}$ on $C_{n+1}$ and by zero elsewhere. Then
$x_{n+1}a_n=x_n$. Every $v\in M_n$ is obtained by applying the
zero extension of $u_{n+1,v}$ to $x_{n+1}$, and this map strictly
decreases the index. Thus the $x_n$ generate over $A$ and $MJ=M$.

For $F\in\End_A M$ we now have $F(x_n)=F(x_{n+1})a_n\in C_n$.
Using this also at $n+1$ gives the compatibility in
\eqref{eq:coherent}. Therefore $F$ comes from $S$ as before.
The underlying actions on $M$ are identical, so all the exchange
properties agree by Proposition~\ref{prop:test}.

The maps $A\to M$, $b\mapsto x_n b$, identify $M$ with the direct
limit of
\[
          A\xrightarrow{a_1\cdot}A\xrightarrow{a_2\cdot}A
                       \xrightarrow{a_3\cdot}\cdots.
\]
Indeed, if $x_n b=0$, then $b$ annihilates $C_n$ by \eqref{eq:free}
applied to its restriction to $C_n$. Consequently $a_n b=0$.
This proves injectivity of the induced map from the direct limit.
The free presentation by $1-\sigma$ as above proves the upper bound
on projective dimension. Since $J^d$ annihilates the first $d$ summands,
$\bigcap_d J^d=0$ by faithfulness. Now $MJ=M$ forces
$\Hom_A(M,A)=0$, so $M_A$ cannot be projective.
\end{proof}

\section{A counterexample over a ring of order eight}\label{sec:kron}

We now transfer the example to a commutative local ring. Two linear maps
will suffice to encode all the operators acting on the original module.
For infinite-dimensional representations this use of the Kronecker quiver
has a precedent in Ringel's embedding of the three-arrow problem into
the two-arrow problem \cite{Ringel99,RingelInf}. We give a direct
construction with rational functions, following the idea of
\cite[pp.~40--41]{RingelInf}. We need control of the finite topology
as well as the abstract endomorphism ring.

\begin{lemma}\label{lem:poles}
Let $H$ be a vector space over a field $k$, let
$\kappa=\max(\aleph_0,|k|)$ and let $(b_i)_{i\in I}$ be a family of at
most $\kappa$ linear endomorphisms of $H$. Its centralizer in $\End_k H$
is isomorphic as a topological ring to the endomorphism ring of a pair
of linear maps $p,q:U\rightrightarrows W$. We can arrange that $p$ is
injective, $pU+qU=W$ and
$\dim_k W\le\max(\aleph_0,|I|,\dim_k H)$.
\end{lemma}

\begin{proof}
In $D=H\oplus H$ take the two axes, the diagonal and the graphs of the
$b_i$, indexed as $(D_j)_{j\in J}$. Assign distinct monic irreducible
polynomials $P_j\in k[X]$ to these subspaces. For infinite $k$ linear polynomials
suffice. Over a finite field, a monic irreducible factor of one plus the
product of any finite list supplies a new one.

Write $K=k(X)$ and let $\mathcal P_P$ be spanned over $k$ by the
fractions $X^a/P^n$ with $0\le a<\deg P$ and $n\ge1$. Inside
$K\otimes_k D$ put
\[
 U=\bigoplus_{j\in J}\mathcal P_{P_j}\otimes_k D_j,\qquad W=D\oplus U.
\]
These sums are direct by uniqueness of partial fractions. Take $p$ to be
inclusion and $q$ multiplication by $X$. Since $P_j$ is monic,
$X^{\deg P_j}/P_j$ differs from $1$ by a proper fraction with denominator
$P_j$. Thus $XU\subseteq W$ and $U+XU$ contains all $D_j$, hence all
of $D$. The dimension bound follows from the displayed description.

An endomorphism $(g_U,g_W)$ of the pair is determined by $g=g_W$
with $gU\subseteq U$ and $g(Xu)=Xg(u)$ for $u\in U$, since $g_U=g|_U$. If $w\in D_j$, then
\[
                g(w/P_j^n)=g(w)/P_j^n \qquad(n\ge1).
\]
Indeed, $X^a w/P_j^n$ belongs to $U$ for $0\le a<n\deg P_j$ by successive
division by $P_j$. We can therefore commute $g$ past each power of $X$
in $P_j^n$ on this input. Project to $K\otimes_k(D/D_j)$. Every element
of $W$ has image regular at $P_j$, so the image of $g(w)$ remains
regular after division by every power of $P_j$. Coordinatewise this
forces the image to vanish. We have proved $g(D_j)\subseteq K\otimes_k D_j$.

The axes and diagonal now give $g|_D=f\oplus f$ for a linear map
$f:H\to K\otimes_k H$. If $z\in H$ occurs as the coefficient of
$X^a/P_j^n$ in $f(v)$, then $(z,0)$ and $(0,z)$ both lie in $D_j$,
by considering $g(v,0)$ and $g(0,v)$. Each subspace on our list forces
$z=0$. Since the polynomial part of an element of $W$ is constant,
$f(H)\subseteq H$. The graph conditions give $fb_i=b_if$.

Conversely, acting on the coefficients by $f\oplus f$ extends every
such $f$ to an endomorphism of the pair. The fraction identity and
commutation with $X$ force this extension. This extension depends continuously on $f$
because each vector involves only finitely many coefficients, and
restriction to constants is continuous in the other direction.
\end{proof}

\begin{corollary}\label{cor:kronecker}
Over every field $k$ the two-arrow Kronecker quiver has a representation
of cardinality $\max(\aleph_0,|k|)$ with finite exchange and without
countable exchange.
\end{corollary}

\begin{proof}
Use the vector space of $M$ in Theorem~\ref{thm:main} and the right
multiplications by elements of $B$. Their centralizer is $\End_B M$.
View the pair of maps as a right module over the path algebra, with paths
multiplied in traversal order. Its endomorphisms are pairs $(g_U,g_W)$ with
$g_W p=p g_U$ and $g_W q=q g_U$. The finite topology is pointwise convergence on
$U\oplus W$. A topological ring isomorphism preserves summability and
sums in both directions, as can be seen from the net of finite partial
sums. Proposition~\ref{prop:test} gives the assertion. The dimension
bound gives the upper bound on cardinality. It is attained because $W$
contains a copy of $M$, which is infinite-dimensional over $k$ since
the vectors $x_n$ belong to distinct direct summands.
\end{proof}

\begin{lemma}\label{lem:square}
Let $\rho:E'\to E$ be a continuous surjective unital homomorphism between
endomorphism rings with their finite topologies, with $(\ker\rho)^2=0$.
For any index set, exchange for the module with endomorphism ring $E$
implies exchange for the module with endomorphism ring $E'$.
The converse holds if each summable family with sum $1$ in $E$ on this
index set lifts to such a family in $E'$.
\end{lemma}

\begin{proof}
Let $(x_i)_{i\in I}$ be summable in $E'$ with sum $1$. Take an orthogonal
refinement of $(\rho(x_i))$ as in Proposition~\ref{prop:test}.
Lift the left coefficients to obtain $h_i\in E' x_i$ mapping to its terms.
Then $e_i=3h_i^2-2h_i^3$ is idempotent since $(h_i^2-h_i)^2=0$.
We have $\rho(e_i)=\rho(h_i)$ and $e_i\in E' x_i$, so the $e_i$
are summable. Their sum $v$ belongs to $1+\ker\rho$, with $v^{-1}=2-v$.
For $\ell\notin\{i,j\}$ we have
$e_i e_\ell e_j=(e_i e_\ell)(e_\ell e_j)=0$. Consequently
$e_i v^{-1}e_j=\delta_{ij}e_i$, and $(v^{-1}e_i)$ is the required
refinement. For the converse, lift the family and apply $\rho$ to an
orthogonal refinement of the lifted family.
\end{proof}

\begin{proposition}\label{prop:localtwo}
Let $R$ be a commutative local ring with residue field $k$ and maximal
ideal $\mathfrak m$ satisfying $\mathfrak m^2=0$ and
$\dim_k\mathfrak m=2$. There is a faithful $R$-module of cardinality
at most $\max(\aleph_0,|k|)$ with finite exchange and without countable
exchange.
\end{proposition}

\begin{proof}
Take $p,q$ from the proof of Corollary~\ref{cor:kronecker}. Use a basis
$\alpha,\beta$ of $\mathfrak m$ to define a surjection
$\phi:\mathfrak m\otimes_k U\to W$ with components $p,q$.
Take the free $R$-module $F$ on a basis of $U$, so that
$F/F\mathfrak m=U$ and $F\mathfrak m=\mathfrak m\otimes_k U$.
Set $L=F/\ker\phi$. Then $L/L\mathfrak m=U$, $L\mathfrak m=W$ and
the two basis elements of $\mathfrak m$ induce $p,q$. Their linear
independence as maps follows because any nonzero combination acts on $U$
by multiplication by a nonzero element of $k(X)$. This proves faithfulness.
The cardinality bound follows from $|R|=|k|^3$ and the bound on $U$.

The actions on the two layers give a continuous map from $\End_R L$
to the endomorphism ring of the pair. Its kernel has square zero.
To lift $(g_U,g_W)$, lift the entries of the column-finite matrix of $g_U$
to $R$, taking zero to zero. The resulting map on $F$ acts on
$F\mathfrak m$ by $1\otimes g_U$. Since $\phi(1\otimes g_U)=g_W\phi$, it
descends to $L$ and induces $(g_U,g_W)$. For a summable family the lifts
remain summable, since only finitely many matrices are nonzero on any
fixed column. If the original sum is $1$, correct one lift by the
difference between $1$ and the lifted sum. Lemma~\ref{lem:square}
applies. No section of $R\to k$ is needed.
\end{proof}

\begin{theorem}\label{thm:artinian}
For a commutative Artinian ring $R$ the following are equivalent.
\begin{enumerate}
\item Every ideal of $R$ is principal.
\item Every $R$-module has full exchange.
\item Every $R$-module with finite exchange has countable exchange.
\item $R$ has finite representation type, i.e., there are only finitely
many isomorphism classes of finitely generated indecomposable modules.
\end{enumerate}
If these conditions fail, there is a counterexample to (3) of
cardinality at most $\max(\aleph_0,|k|)$ for some residue field $k$ of $R$.
\end{theorem}

\begin{proof}
Restriction of scalars along a surjection preserves all the exchange
properties by Proposition~\ref{prop:test}. Full exchange is closed
under finite direct sums. Indeed, for a summand $M_1\oplus M_2$ first
exchange $M_1$, then exchange the image of $M_2$ in the quotient by
$M_1$, using the complement obtained in the first step to lift the
new summands. The decomposition of $R$ into its finitely many Artinian
local factors thus reduces the proof to the local case.

Write $\mathfrak m$ for the maximal ideal and $k$ for the residue field.
If $\dim_k(\mathfrak m/\mathfrak m^2)\ge2$, quotient by $\mathfrak m^2$
and then by a subspace of codimension two in the radical. The resulting
ring satisfies Proposition~\ref{prop:localtwo}. Otherwise
$\mathfrak m=(t)$ by Nakayama's lemma. Since $\mathfrak m$ is nilpotent,
each nonzero element is a unit times a power of $t$, and all ideals
are principal.

Suppose $t^h=0$ and $t^{h-1}\ne0$. Free $R$-modules have full exchange
by induction on $h$. For vector spaces choose a basis of the quotient
by the given summand from the images of bases of the prescribed
summands, and lift those basis vectors back to their original summands.
For $h>1$ reduce a free module modulo $(t^{h-1})$. Reduction of
column-finite matrices is continuous and surjective with square-zero
kernel, so Lemma~\ref{lem:square} gives the induction step.

For an arbitrary $R$-module $L$, lift a $k$-basis of $Lt^{h-1}$ to $L$
under multiplication by $t^{h-1}$. These lifts freely generate a submodule
$P$. Indeed, the resulting map from a free module is injective on its
socle, the submodule obtained by multiplication by $t^{h-1}$, which meets every
nonzero submodule by nilpotence. Also $R$ is injective over itself.
A map $(t^i)\to R$ sends $t^i$ into the annihilator of $t^{h-i}$,
which is $(t^i)$, so the map extends by multiplication. The same
Baer criterion works for free modules since the image of any such
ideal lies in a finite subsum. Thus $P$ splits off and its complement
is annihilated by $t^{h-1}$. Induction on $h$ now proves full exchange
for $L$. The implication from (2) to (3) is immediate.

The equivalence of (1) and (4) is classical \cite[Theorem~3.3]{FH}.
Here is a direct verification in our setting. When (1) holds, the
preceding splitting argument expresses each module over a local
factor as a direct sum of copies of $R/(t^i)$ for $1\le i\le h$,
where $R$ now denotes that factor. Conversely, pass to the quotient
with square-zero radical of dimension two used above. For each
$d\ge1$ use the construction $F/\ker\phi$ in
Proposition~\ref{prop:localtwo} with $U=W=k^d$, $p=1$ and $q$ a
single nilpotent Jordan block. Surjectivity of $\phi$ follows from
$p=1$. The endomorphism ring maps onto the centralizer $k[q]$ with
square-zero kernel by the same lifting argument. The centralizer
is generated by $q$ because the block has a cyclic vector. It is
local. An idempotent mapping to zero lies in the square-zero kernel
and vanishes. If it maps to one, apply this to its complement. These
indecomposable modules have different top dimensions $d$, also
when viewed as modules over the original ring.
\end{proof}

\begin{corollary}\label{cor:split}
Let $A$ be a finite-dimensional local $k$-algebra with $A/\rad A=k$
via the structure map. Finite exchange implies countable exchange
for every right $A$-module if and only if $A\simeq k[X]/(X^h)$
for some $h\ge1$.
\end{corollary}
\begin{proof}
Put $J=\rad A$. If $\dim_k J/J^2\ge2$, the algebra
$A/J^2=k\oplus J/J^2$ has a quotient $k[X,Y]/(X,Y)^2$, and
Proposition~\ref{prop:localtwo} applies. Otherwise choose $t\in J$
whose image spans $J/J^2$. Then $J^i=kt^i+J^{i+1}$ for $i\ge1$.
Nilpotence gives $A=k[t]$, with the stated presentation for $h$
the nilpotency index of $t$. Apply Theorem~\ref{thm:artinian}.
\end{proof}

\begin{theorem}\label{thm:eight}
The smallest order of a finite unital ring admitting a right module
with finite exchange but without full exchange is eight. Exactly two
rings of that order have this property up to isomorphism. They are
\[
        \mathbb F_2[X,Y]/(X,Y)^2,\qquad
        (\mathbb Z/4\mathbb Z)[Y]/(2Y,Y^2).
\]
Both admit faithful countable examples failing countable exchange.
\end{theorem}

\begin{proof}
Both displayed rings satisfy Proposition~\ref{prop:localtwo}.
Semisimple rings have full exchange for all modules, by the same
quotient argument as for vector spaces, selecting simple summands
whose images form a direct sum equal to the quotient.
Rings of prime order are fields, and order six gives
$\mathbb F_2\times\mathbb F_3$ by the primary decomposition of the
additive group.

Consider a ring $R$ of order four or eight with nonzero
Jacobson radical $J$. By the structure theorem for semisimple rings,
$R/J$ is $\mathbb F_2$, $\mathbb F_4$
or $\mathbb F_2\times\mathbb F_2$. In the last two cases $|J|=2$
and $J^2=0$, ruling out $\mathbb F_4$ by its action on $J$.
For the product, lift the two complementary idempotents
(using $3x^2-2x^3$ on one lift and taking its complement).
Exactly one of the four corners of $J$ is nonzero. A diagonal corner
gives a direct product of $\mathbb F_2$ and a ring of order four with
residue field $\mathbb F_2$. The latter is covered by the next paragraph,
and full exchange passes to modules over the product by closure under
finite direct sums. An off-diagonal
corner gives the ring of upper triangular $2\times 2$ matrices over $\mathbb F_2$,
up to exchanging the vertices. Modules over this ring are single linear
maps. Splitting kernel and image expresses such a map as a sum of three
maps of the forms $V\to0$, $0\to V'$ and $1_{V''}$. Each has the
topological endomorphism ring of a vector space and hence full exchange.

Finally, if the quotient is $\mathbb F_2$, every element is a sum of
an integer multiple of $1$ and an element of $J$. When $J/J^2$ is
cyclic, lift a generator to $t$. Expanding products of $i$ elements
of $J$ modulo $J^{i+1}$ gives
\[
        J^i/J^{i+1}=\mathbb F_2\bigl(t^i+J^{i+1}\bigr)
           \qquad(i\ge1).
\]
Nilpotence now expresses every element of $R$ as an integer
polynomial in $t$. Hence the ring $R$ is commutative with principal maximal
ideal and Theorem~\ref{thm:artinian} applies. Otherwise $|J|=4$ and
$J^2=0$, so $R$ is again commutative. Since $2\in J$ we have $2J=0$,
so $J$ is a two-dimensional $\F_2$-space. In characteristic two
choose a basis $X,Y$ of $J$. Otherwise $2\ne0$ and $4=0$, so
extend $2$ to a basis $2,Y$. The indicated presentations surject onto
$R$ and have the same order. The two rings are not isomorphic, since
their characteristics are two and four.
\end{proof}
\begin{remark}\label{rem:flat}
The transfer to a ring of order eight changes the flat dimension. Over either ring $R$ of
Theorem~\ref{thm:eight}, the module $L$ of Proposition~\ref{prop:localtwo}
has infinite flat dimension. To see that $\ker\phi$ is nonzero,
choose $0\ne w\in D_j$ and put $u=w/P_j^2$. Then $u,Xu\in U$ and
\[
       0\ne\beta\otimes u-\alpha\otimes Xu\in\ker\phi.
\]
Indeed, $q(u)=p(Xu)$. This kernel of $F\to L$ is a direct sum of
copies of $k=R/\mathfrak m$. The kernel of
$R\to k$ is $k^2$ as an $R$-module, so iterating these free
presentations gives nonzero terms in every degree and zero
differentials after tensoring with $k$.
\end{remark}

\section*{Methodology}
The text is primarily AI-generated. OpenAI's ChatGPT was used to
explore candidate constructions,
develop proofs and search the literature. The precise model versions
for the early conversations could not be established. GPT-6.3 Astra Pro
was used for English drafting and review. OpenAI's Codex (GPT-6) was also used to revise
the text, check the normal-form argument and the changes of rings
in separate passes and check the references, notation and typeset
formulas. No proof assistant was used to verify the proofs.

\end{document}